\documentclass[11pt,letterpaper,onecolumn]{article}
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1.08in,headheight=14pt,headsep=16pt,footskip=30pt]{geometry}
\usepackage{xcolor,fancyhdr,tikz}
\definecolor{ink}{HTML}{164B5B}
\usepackage[colorlinks=true,allcolors=ink,bookmarksopen=true]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\lead}[1]{\textbf{#1.}\enspace}
\newcommand{\refurl}[2]{\href{#1}{#2}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\widetilde{\mathbb E}}

\hypersetup{pdftitle={Four Results on Sum-of-Squares Refutations of a Single Boolean Equality},pdfauthor={Dimche Kostadinov},pdfsubject={Proof complexity},pdfkeywords={sum of squares, Subset Sum, knapsack equality, proof complexity, pseudoexpectations, Boolean cube}}
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{bracehtipdownleft}{23DF}
\pdfglyphtounicode{bracehtipdownright}{200B}
\pdfglyphtounicode{bracehtipupleft}{200B}
\pdfglyphtounicode{bracehtipupright}{200B}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrightbt}{23A0}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{floorleftbig}{230A}
\pdfglyphtounicode{floorrightbig}{230B}
\pdfglyphtounicode{floorleftBig}{230A}
\pdfglyphtounicode{floorrightBig}{230B}
\pdfglyphtounicode{floorleftbigg}{230A}
\pdfglyphtounicode{floorrightbigg}{230B}
\pdfglyphtounicode{floorleftBigg}{230A}
\pdfglyphtounicode{floorrightBigg}{230B}
\pdfglyphtounicode{ceilingleftbig}{2308}
\pdfglyphtounicode{ceilingrightbig}{2309}
\pdfglyphtounicode{ceilingleftBig}{2308}
\pdfglyphtounicode{ceilingrightBig}{2309}
\pdfglyphtounicode{ceilingleftbigg}{2308}
\pdfglyphtounicode{ceilingrightbigg}{2309}
\pdfglyphtounicode{ceilingleftBigg}{2308}
\pdfglyphtounicode{ceilingrightBigg}{2309}
\pdfglyphtounicode{angbracketleftbig}{27E8}
\pdfglyphtounicode{angbracketrightbig}{27E9}
\pdfglyphtounicode{angbracketleftBig}{27E8}
\pdfglyphtounicode{angbracketrightBig}{27E9}
\pdfglyphtounicode{angbracketleftbigg}{27E8}
\pdfglyphtounicode{angbracketrightbigg}{27E9}
\pdfglyphtounicode{angbracketleftBigg}{27E8}
\pdfglyphtounicode{angbracketrightBigg}{27E9}
\fi
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\sgn}{\operatorname{sgn}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Four Results on Sum-of-Squares Refutations\\[3pt] of a Single Boolean Equality\par}
\vspace{7pt}
{\large The largest weights, degree four, threshold tails, and the number of squares\par}
\vspace{11pt}
{\large Dimche Kostadinov}\footnote{Independent researcher, Zurich, Switzerland. This work was done in a private capacity. Appendix~\ref{app:status} states what has been checked, by whom and how, and describes the use of AI tools.}\\[3pt]
{\small December 2026}
\end{center}
\vspace{4pt}

\begin{abstract}
\noindent Let \(g(x)=\sum_i w_ix_i-T\) be an affine function with no zero on the Boolean cube, as in an infeasible instance of \textsc{Subset Sum}. A sum-of-squares refutation is an identity \(-1=\sum_{i\le r}p_i^2+gh\) on the cube. Its cost has two measures: the degree, and the number \(r\) of squares. This paper collects four results that relate these costs to elementary data of the weights.
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item[\textbf{I.}] \emph{A sufficient condition from the largest weights.} If the \(q\) largest weights sum to less than \(T\), and \(T\) is less than the total minus the \(q-1\) largest, then no refutation of degree \(2q\) exists. Nothing is assumed about the middle of the cube.
\item[\textbf{II.}] \emph{An exact test at degree four.} Add the imbalance \(|W-2T|\) to the list of absolute weights and repeatedly replace the two largest entries by their difference while they exceed half the total. A refutation of degree at most four exists exactly when one positive entry remains.
\item[\textbf{III.}] \emph{A necessary condition at every degree.} If no refutation of degree \(2q\) exists, each side of the hyperplane contains at least \(\sum_{j<q}\binom{2q}{j}\) vertices of the cube, in every dimension, and this is sharp.
\item[\textbf{IV.}] \emph{The number of squares.} At degree two the minimum number of squares is determined exactly. At degree four every refutation with \(r\) squares has \(n\le 6+205r\), and a family with distinct subset sums needs only \(2(n-3)\) squares. So the number of squares can be forced to grow linearly while the degree stays four.
\end{enumerate}
The parts can be read independently. They are ordered from a sufficient condition, to an exact answer in the first open case, to a necessary condition, to a second measure of cost. Section~\ref{sec:guide} is a reading guide. Appendix~\ref{app:status} states exactly what has been checked by computation and in the Lean proof assistant, and what has not.
\end{abstract}

\setcounter{tocdepth}{1}
{\small\setlength{\parskip}{0pt}\tableofcontents}

\clearpage
\section{Overview and reading guide}\label{sec:guide}

\subsection{The setting}
Fix real weights \(w_1,\ldots,w_n\) and a target \(T\), and put \(g(x)=\sum_iw_ix_i-T\) for \(x\in\{0,1\}^n\). If \(g\) has no zero on the cube, the instance of \textsc{Subset Sum} has no solution. A \emph{refutation of degree \(d\)} is an identity
\[
  -1=\sum_{i=1}^r p_i(x)^2+g(x)\,h(x)\qquad\text{valid for all }x\in\{0,1\}^n,
\]
in which the \(p_i\) are real polynomials of degree at most \(\lfloor d/2\rfloor\) and the multiplier \(h\) has degree at most \(d-1\). At a zero of \(g\) the right side would be nonnegative, so the identity certifies that there is none. The \emph{degree} \(D\) of the instance is the least \(d\) that admits such an identity, and \(D\le n+1\) always. The dual object is a \emph{pseudoexpectation}: a linear functional on polynomials of degree at most \(2q\) that has mass one, is nonnegative on squares and vanishes on all permitted multiples of \(g\). One exists exactly when there is no refutation of degree \(2q\); we then say that \emph{order \(q\) survives}.

For equal weights the degree is known exactly, by theorems of Grigoriev~\cite{G} and of Lee, Prakash, de Wolf and Yuen~\cite{LP}. This paper concerns arbitrary weights. A companion paper~\cite{K1} determines the degree when two whole layers of the cube are separated by the target, and shows that in general the degree is not determined by the comparisons alone. Here the questions are different: what can be read from a few simple quantities, in both directions, and what a refutation costs beyond its degree.

\subsection{Four statements and how they fit together}

\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}p{0.75cm}p{3.6cm}p{5.6cm}p{4.0cm}@{}}
\toprule
Part & Data used & Statement & Kind\\
\midrule
I & The \(q\) largest weights and the total & \(b_q<T<W-b_{q-1}\) and \(n\ge2q+1\) imply \(D>2q\) & Sufficient for high degree\\
II & The sorted list of absolute weights with the imbalance & The differencing process ends in one positive entry if and only if \(D\le4\) & Exact, at degree four\\
III & The number of vertices on each side of the hyperplane & \(D>2q\) implies at least \(\sum_{j<q}\binom{2q}{j}\) vertices on each side & Necessary for high degree\\
IV & The number \(n\) of nonzero weights & A degree-four refutation with \(r\) squares has \(n\le6+205r\) & A second cost: length\\
\bottomrule
\end{tabular}
\end{center}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,
  box/.style={draw=ink,rounded corners=3pt,align=center,inner sep=5pt,text width=4.3cm,fill=ink!5},
  mid/.style={draw=black!60,rounded corners=3pt,align=center,inner sep=6pt,text width=3.6cm,fill=black!4},
  arr/.style={->,black!60}]
\node[mid] (m) at (0,0) {\textbf{One identity}\\ \(-1=\sum_{i\le r}p_i^2+gh\)\\ degree \(d\), length \(r\)};
\node[box] (a) at (-5.3,1.85) {\textbf{Part I}\\ the ends of the list\\ force \(D>2q\)};
\node[box] (b) at (5.3,1.85) {\textbf{Part II}\\ differencing decides\\ \(D\le4\) exactly};
\node[box] (c) at (5.3,-1.85) {\textbf{Part III}\\ \(D>2q\) forces\\ two large sides};
\node[box] (d) at (-5.3,-1.85) {\textbf{Part IV}\\ few squares force\\ few variables};
\draw[arr] (m) -- (a); \draw[arr] (m) -- (b); \draw[arr] (m) -- (c); \draw[arr] (m) -- (d);
\draw[arr,dashed] (a) -- node[above,font=\scriptsize,text=black!70]{order-two case} (b);
\end{tikzpicture}
\caption{How the parts relate. Part~II uses the order-two case of Part~I as its terminal step and reproves it there. The degree-two criterion of Part~II reappears in Part~IV. Each part is otherwise self-contained.}
\label{fig:map}
\end{figure}

\subsection{The ideas, in the order in which they appear}

\lead{Read the degree from the ends of the list (Part I)} Sort the weights in decreasing order and let \(b_j\) be the sum of the first \(j\). Every set of at most \(q\) items weighs at most \(b_q\), and every set that omits at most \(q-1\) items weighs at least \(W-b_{q-1}\). If the target lies strictly between these two numbers, the sign of \(g\) is known on the outer layers of the cube. Part~I shows that this alone excludes a refutation of degree \(2q\). The functional that proves it ignores every point of the middle layers, including possible solutions there. Its positivity is obtained by deforming \(g\) to a pure cardinality constraint while the rank of the moment form stays constant.

\lead{The first case with an exact answer (Part II)} Degree two is easy: after adding the imbalance \(|W-2T|\) to the absolute weights, a refutation of degree two exists exactly when one entry exceeds the sum of the others. Part~II settles degree four. The rule is the classical differencing move of number partitioning: replace the two largest entries by their difference. The key step explains why one branch suffices. When the two largest entries exceed half the total, the branch in which they have the same sign is refuted in degree two, so any surviving functional gives it mass zero, and the other branch inherits the full degree budget. When the process stops with no dominant pair, the order-two case of Part~I applies.

\lead{What survival forces (Part III)} Parts~I and~II produce functionals. Part~III goes in the other direction and asks what the existence of a functional implies. The answer is a count that does not depend on the dimension: each side of the hyperplane contains at least \(M_q=\sum_{j<q}\binom{2q}{j}\) vertices, for instance \(22\) at degree six. More precisely, all sets of at most \(q-1\) items among the \(2q\) lightest must lie below the target. Equality is attained in every dimension, and the equality case is characterized.

\lead{A second measure of cost (Part IV)} Degree bounds the size of each square, and says nothing about how many squares are needed. Part~IV studies this number. At degree two it is determined exactly: it is two less than the number of nonzero entries of the list with the imbalance. At degree four the number of variables is at most \(6+205r\) for a refutation with \(r\) squares, so long equalities need many squares. A family with distinct subset sums shows that linearly many suffice. The proof turns the quadratic coefficients of the squares into a symmetric array of vectors and bounds its size by a Gram-matrix estimate; the constant is improved in three steps, from \(897\) to \(477\) to \(205\).

\subsection{How to read this paper}
Each part begins with a box that states its result in a few sentences, and then its own introduction. Each part fixes its own notation; the numbering of sections, theorems and equations runs through the whole paper.
\begin{itemize}
\setlength{\itemsep}{2pt}
\item Parts~I and~III are short and complementary. Together they bracket the degree from two sides.
\item Part~II can be read alone. It restates the one case of Part~I that it needs.
\item Part~IV is the longest. Its first two sections give the theorem and the exact answer at degree two. The remaining sections are the matrix estimate, which uses no proof complexity.
\end{itemize}
The last paragraphs of each part state what the accompanying Lean development proves about it. Appendix~\ref{app:checks} lists the computations, and Appendix~\ref{app:status} gives the verification status of the whole paper.

\subsection{What is not claimed}
These are statements about static real sum-of-squares refutations of one equality with Boolean axioms. They are not lower bounds for algorithms and say nothing about the running time of \textsc{Subset Sum}. The condition of Part~I is sufficient and not necessary, and the condition of Part~III is necessary and not sufficient; the gap between them is open beyond degree four. Part~II is exact at degree four only; the distinction between degrees three and four is proved for at least five nonzero weights. In Part~IV the constant \(205\) is not claimed to be optimal, the upper bound \(2(n-3)\) is for one family, and the exact minimum number of squares at degree four is open. The probabilistic statement at the end of Part~I and the cost estimate at the end of Part~II are proved in the text and are not formalized. The results have not been refereed. No claim of priority is made beyond what each part states about related work.

\clearpage
\part{The Largest Weights Certify Degree}\label{part:outer}

\noindent\fcolorbox{ink!45}{ink!4}{\parbox{\dimexpr\textwidth-2\fboxsep-2\fboxrule}{\small\setlength{\parskip}{4pt}\textbf{Part I in brief.} How much can the largest coefficients of one Boolean equality tell us about its proof degree? Write $b_j$ for the sum of the $j$ largest positive coefficients and $W$ for the total. If $n\ge 2q+1$ and $b_q<T<W-b_{q-1}$, the equality with right hand side $T$ has a degree-$2q$ pseudoexpectation. Its defining functional ignores every point on the middle layers $q+1,\ldots,n-q$, including any exact zeros there. We identify the radical of its moment form and prove positivity by deforming the equality to a cardinality constraint at constant rank. A consequence is a sufficient bound in terms of the squared Euclidean norm and the maximum weight, with a sharp leading constant.}}
\bigskip

\section{What can be read from the ends of the list?}\label{O:sec1}

Consider the seven weights $4,6,8,10,12,14,16$ and the target $49$. Every pair falls short and every set of six exceeds the target. Five-element sets occur on both sides. Parity settles infeasibility immediately. Does a static real sum-of-squares proof of degree four suffice? The answer is no. The signs on the two outer parts of the cube already force this conclusion, independently of the behaviour on triples, quadruples and five-element sets.

Let $w_1\ge\cdots\ge w_n>0$, $W=\sum_i w_i$, $b_j=\sum_{i\le j}w_i$ and $b_0=0$. Put $g(x)=\sum_i w_i x_i-T$ on $\{0,1\}^n$. Write $V_j$ for the space of functions represented by multilinear polynomials of degree at most $j$, with $V_{-1}=0$. The least refutation degree $D$ is the least $d\ge1$ for which the identity
\begin{equation}\label{O:eq:model}
 -1=\sum_i p_i^2+g v,\qquad p_i\in V_{\lfloor d/2\rfloor},\quad v\in V_{d-1}
\end{equation}
holds on the cube. We charge the indicated degrees before reducing products by $x_i^2=x_i$. This is the usual static real system with one equality and the Boolean axioms. Indeed each monomial reduction can be written as a Boolean axiom times a multiplier within the same total degree. If $g$ has a zero, $D=\infty$. Otherwise interpolation of $-1/g$ gives $D\le n+1$.

\begin{theorem}\label{O:th:main}
Let $q\ge1$, $n\ge 2q+1$ and $w_1\ge\cdots\ge w_n>0$. Assume both strict inequalities
\begin{equation}\label{O:eq:main}
                  b_q<T<W-b_{q-1}.
\end{equation}
Then $D>2q$. More precisely, there is a linear functional $\E$ on $V_{2q}$ with $\E(1)=1$, $\E(gv)=0$ for $v\in V_{2q-1}$, and $\E(f^2)\ge0$ for $f\in V_q$. Its moment form on $V_q$ has rank $\binom nq$.
\end{theorem}

Every set of at most $q$ indices weighs at most $b_q$. Every set missing at most $q-1$ indices weighs at least $W-b_{q-1}$. Thus $g$ is strictly negative on the first group and strictly positive on the second. At equality in either hypothesis an extremal set is itself a zero of $g$. The reciprocal used below would be undefined on that set.

Applying the functional to \eqref{O:eq:model} proves the degree assertion. Complementing the variables replaces $T$ by $W-T$ without changing degree. In the opening example $b_2=30$, $W-b_1=54$ and $W-T=21$. Requiring the same two-weight margin at both ends would miss this example.

\lead{Relation to previous results}
The unit-coefficient equation is a classical source of degree lower bounds. Grigoriev~\cite{G} treats the fractional cardinality obstruction. Lee, Prakash, de Wolf and Yuen~\cite[Theorem 1.3]{LP} obtain the corresponding upper bound in the symmetric setting. Potechin~\cite{Pot} derives the unit-weight lower bound from permutation symmetry. In that setting permuting variables leaves the equation unchanged. For arbitrary positive coefficients we retain only the signs on selected layers. In particular, \eqref{O:eq:main} can hold when there is no gap between whole consecutive layers at the target. The analysis of unweighted minimum knapsack inequalities in~\cite{KSZ} concerns a different constraint and rank convention.

The maximum-degree characterization in~\cite{K1} assumes a missing target and deals with exact degrees in a different regime. Here the witness works even with zeros in the untested layers. Part~II uses only the order-two instance of Theorem~\ref{O:th:main} to analyze pair differencing.

\section{Deleting the middle layers}\label{O:sec2}

Identify points with subsets of $[n]$. Set $Y=\sum_i x_i$, $\chi=(-1)^Y$, $\beta=n-q$ and
\[
 C=\{x:q<Y(x)\le\beta\},\qquad h(Y)=\prod_{j=q+1}^{\beta}(Y-j).
\]
The degree of $h$ is $n-2q$. The hypothesis gives $g<0$ below $C$ and $g>0$ above $C$. Hence the signed sum
\begin{equation}\label{O:eq:functional}
                  L_g(f)=\sum_{x\notin C}\chi(x)\frac{h(Y(x))}{g(x)}f(x)
\end{equation}
is well defined. The denominator is evaluated only where its sign is prescribed.

Every polynomial of degree at most $n-1$ has zero alternating sum. Each of its multilinear monomials omits a variable, and the two values of that variable cancel. Thus
\[
    L_g(gv)=\sum_{x}\chi(x)h(Y(x))v(x)=0
                \qquad (v\in V_{2q-1}).
\]
To prove positivity we first determine exactly which directions have zero pairing against every test polynomial.

\begin{lemma}\label{O:lem:middle}
The kernel of restriction from $V_{n-q-1}$ to functions on $C$ is $hV_{q-1}$.
\end{lemma}
\begin{proof}
Fix $A\in C$ and put $b=|A|$. The polynomial
\[
           \prod_{i\notin A}(1-x_i)\prod_{j=q+1}^{b-1}(Y-j)
\]
has degree at most $n-q-1$. On $C$ the first factor forces the set to lie inside $A$ and the second excludes every smaller possible cardinality. Its value at $A$ is nonzero. Restriction is therefore onto, and its kernel has dimension
\[
 \sum_{j=0}^{n-q-1}\binom nj-\sum_{j=q+1}^{n-q}\binom nj
   =\sum_{j=0}^{q-1}\binom nj.
\]
The proposed subspace lies in the kernel and has this dimension. In fact, if $hv=0$ for $v\in V_{q-1}$, then $v$ vanishes at every set of size at most $q-1$. Those values determine $v$ by triangular inversion of $v(A)=\sum_{S\subseteq A}v_S$ in the monomial basis.
\end{proof}

\begin{lemma}\label{O:lem:rad}
For any affine $g$ with the indicated strict signs outside $C$, the radical of $(f,u)\mapsto L_g(fu)$ on $V_q$ equals $gV_{q-1}$.
\end{lemma}
\begin{proof}
For the nondegenerate pairing $\langle a,u\rangle_\chi=\sum_x\chi(x)a(x)u(x)$ on all functions one has
$V_q^\perp=V_{n-q-1}$. Inclusion follows from alternating summation and dimensions agree by binomial symmetry.

Given $f$ in the radical, define $a=hf/g$ outside $C$ and $a=0$ on $C$. Then $a\in V_q^\perp$. Lemma~\ref{O:lem:middle} gives $a=hv$ for some $v\in V_{q-1}$. It follows that $f=gv$ outside $C$. Both functions lie in $V_q$ and agree on $Y\le q$, hence agree everywhere. Conversely $L_g(gvu)=0$ for $v\in V_{q-1}$ and $u\in V_q$. Multiplication by $g$ on $V_{q-1}$ is injective by the same low-layer interpolation. Subtracting the dimension of the radical from $\dim V_q$ gives $\binom nq$.
\end{proof}

\section{Positivity at constant rank}\label{O:sec3}

\begin{proof}[Proof of Theorem~\ref{O:th:main}]
Join $g$ to $Y-\beta$ by $g_\lambda=(1-\lambda)g+\lambda(Y-\beta)$, $0\le\lambda\le1$. The signs outside $C$ stay strict. In a fixed monomial basis the entries of the moment matrix vary continuously, and Lemma~\ref{O:lem:rad} fixes its rank. Consequently its numbers of positive and negative eigenvalues are constant. This argument permits zeros of $g_\lambda$ on the discarded layers throughout the path.

At $\lambda=1$ cancel the factor $Y-\beta$ formally in $h$ and call the resulting polynomial $p$. Since $\deg(pf^2)\le n-1$ for $f\in V_q$, its full alternating sum vanishes. Among the omitted layers only $Y=\beta$ contributes, giving
\[
      L_{Y-\beta}(f^2)=(-1)^{\beta+1}p(\beta)
                    \sum_{Y(x)=\beta}f(x)^2,\qquad p(\beta)>0 .
\]
The convention for an empty product covers $n=2q+1$. Thus $L=(-1)^{\beta+1}L_g$ is positive semidefinite on squares of order $q$.

Finally $L(1)>0$. Otherwise Cauchy--Schwarz gives $L(x_S)=0$ for every squarefree monomial $x_S$ with $|S|\le q$. Idempotence gives $L(x_S^2)=0$, so every row of the Gram matrix vanishes by another application of Cauchy--Schwarz. This contradicts its positive rank. Take $\E=L/L(1)$ on $V_{2q}$.
\end{proof}

\section{Two consequences}\label{O:sec4}

\subsection{A sharp coefficient for a norm bound}

Let $M=w_1$, $s_{\rm eff}=\sum_i w_i^2/M^2$ and $t=\min(T,W-T)$.

\begin{corollary}\label{O:cor:eff}
For $0<T<W$ and $q\ge1$,
\[
                 (2t/W)s_{\rm eff}\ge 2q\quad\Longrightarrow\quad D>2q.
\]
No threshold $cq+K$ with fixed $c<2$ and fixed $K$ can replace $2q$ uniformly.
\end{corollary}
\begin{proof}
The left hand side is at most $n$ and at most $2t/M$, since $\sum_i w_i^2\le MW$. If $n=2q$, equality forces every weight to equal $M$ and the target to be the midpoint, which is attained. Otherwise $n\ge2q+1$ and $b_q\le qM\le t$. Equality $b_q=t$ yields an actual solution, possibly by complementation. Strict inequality permits Theorem~\ref{O:th:main}.

For sharpness take $2q-1$ copies of $2$ and target $2q-1$. The score is $2q-1$. The odd target is missing and the interpolation bound gives $D\le 2q$. This suffices for the claimed impossibility and agrees with the unit-weight degree after scaling~\cite{G,LP}.
\end{proof}

\subsection{A rounded midpoint}

For independent uniform $w_i\in\{1,\ldots,R\}$, let $R=2^n$, $T=\lfloor W/2\rfloor$, $0<\rho<1-1/\sqrt 2$ and $q=\lfloor \rho n\rfloor$. For each sufficiently large $n$, Theorem~\ref{O:th:main} applies with probability at least $1-\exp(-\Omega_\rho(n))$.

Indeed put $u_i=w_i/R$, $a=1-\rho$ and $F(u)=u/2-(u-a)_+$. Every selection of $q$ entries has sum at most $qa+\sum_i(u_i-a)_+$ in units of $R$. Hence
\[
 \frac{W/2-b_q}{R}\ \ge\ \sum_i F(u_i)-qa .
\]
On $[0,1]$ the function has range $[0,a/2]$, Lipschitz constant $1/2$, and integral $1/4-\rho^2/2$. Its discrete mean differs from the integral by at most $1/(4R)$. Indeed the error on a cell of width $1/R$ is bounded by the integral of half the distance from its right endpoint, namely $1/(4R^2)$. With $\delta=1/4-\rho+\rho^2/2>0$, Hoeffding's inequality~\cite{H} gives, once the expression in parentheses is positive,
\[
 \Pr[b_q\ge T]\le
 \exp\!\left(-\frac{2n}{(a/2)^2}
       \left(\delta-\frac1{4R}-\frac1{2nR}\right)^2\right).
\]
Here $1/(2nR)$ pays for rounding the integral total to its lower midpoint. On $b_q<T$ the upper inequality in \eqref{O:eq:main} follows from $T\le W/2$. 
The degree test itself does not establish that the target is missing. A separate estimate shows that the two events occur together with probability $1-O(n^{-1/2})$. A hit gives signs $\epsilon_i\in\{-1,1\}$ with $\sum_i\epsilon_iw_i\in\{0,-1\}$. For fixed signs, expose the first $n-1$ weights modulo $R/2$ using representatives in $[1,R/2]$. Their remaining high bits are independent fair bits. The partial signed sum is now a translate of $R/2$ times a binomial variable, since a negative fair bit has the law of a positive fair bit minus one. For either target $0$ or $-1$, the last weight lies in a specified residue class modulo $R/2$. Exactly two integers in $[1,R]$ have that residue. Each determines at most one binomial value. The four possible pairs of target and last weight contribute at most four central binomial masses divided by $R$. The union bound over all sign patterns is therefore at most
\[
   \frac{4\cdot 2^n}{R}\,2^{-(n-1)}
       \binom{n-1}{\lfloor(n-1)/2\rfloor}=O(n^{-1/2}).
\]
Together the estimates give the claimed joint probability, with no independence assumption between the two events.

\lead{What Lean proves about Part I}
The Lean declaration \texttt{Scope18.paper01} proves the exclusion of a degree-$2q$ refutation under the sorted positive hypotheses of Theorem~\ref{O:th:main}. The underlying declaration \texttt{LargestWeights.layer\_witness} constructs a normalized functional by a signed-form argument. The new proofs in \texttt{FiveRank.lean} identify the radical in interpolation coordinates and prove rank $\binom{n}{q}$ for the constructed form. The norm corollary and probability estimate use the written arguments. The formal statement makes no claim about the cost of constructing a moment matrix.

\clearpage
\part{Differencing Decides Degree Four}\label{part:quartic}

\noindent\fcolorbox{ink!45}{ink!4}{\parbox{\dimexpr\textwidth-2\fboxsep-2\fboxrule}{\small\setlength{\parskip}{4pt}\textbf{Part II in brief.} For one real affine equation on the Boolean cube we characterize the existence of a static sum-of-squares refutation of degree at most four. Append the absolute imbalance to the absolute values of the coefficients. While the two largest lengths exceed half the current total in sum, replace them by their difference. The equation admits a quartic refutation exactly when the process ends at a single positive length. The key step is that a child excluded in degree two has zero mass in any order-two pseudoexpectation. Its sibling then inherits the full degree budget. With at least five nonzero coefficients, the test also distinguishes minimum degree four from minimum degree three.}}
\bigskip

\section{A proof question for pair differencing}\label{Q:sec1}

A familiar move in partitioning replaces the two largest entries by their difference~\cite{KK}. The full search also considers their sum~\cite{Korf}. We ask a different question. When does a single path of differences determine the existence of a bounded-degree algebraic proof?

For $w\in\R^n$, $t\in\R$, put $g(x)=w\cdot x-t$. A degree-$d$ refutation is an identity on the Boolean cube
\begin{equation}\label{Q:eq:ref}
   -1=\sum_j f_j^2+g h,\qquad
   \deg f_j\le\lfloor d/2\rfloor,\quad \deg h\le d-1 .
\end{equation}
Use multilinear representatives, with the displayed bounds imposed before multiplying. Write $D$ for the least such positive degree and take $D=\infty$ if the equation has a solution. For a missing target, interpolation gives a certificate by degree $n+1$. Say the equation \emph{survives} a degree if no refutation within that budget exists.

Write $W=\sum_i w_i$ and form a multiset of nonnegative lengths
\[
     \mathcal V=\big\{|W-2t|,\ |w_1|,\ldots,|w_n|\big\}.
\]
In the mathematical rule below zero lengths are dropped. Recompute the half-total $H$ after every replacement.

\begin{theorem}\label{Q:th:test}
Apply the following rules to $\mathcal V$.
\begin{enumerate}
\item An empty list survives degree four. A singleton of positive length fails.
\item With largest two lengths $a\ge b$, stop with survival if $a+b\le H$.
\item Otherwise replace $a,b$ by $a-b$, drop a zero if produced, and repeat.
\end{enumerate}
The output is survival exactly when $D>4$. Moreover $D>2$ if and only if the initial list is empty or its largest length is at most the initial half-total. If $\#\{i:w_i\ne0\}\ge5$, $D=4$ exactly when the degree-two test gives survival and the degree-four test gives failure.
\end{theorem}

For example, with weights $8,7,6,4,2$ and target $27/2$ the initial imbalance vanishes. The sequence of positive lists is
\[
 (8,7,6,4,2)\ \longrightarrow\ (6,4,2,1)\
     \longrightarrow\ (2,2,1)\ \longrightarrow\ (1).
\]
No initial length dominates. The minimum degree is four. In contrast, five unit weights at target $5/2$ stop at the first pair. The target is missing even though the equation survives degree four. Four unit weights at target $2$ also survive and admit an exact solution.

\lead{Why the number of active coefficients matters}
Two unit weights at target $1/2$ give three lengths $(1,1,1)$ including the imbalance. No entry dominates, but differencing leaves a singleton. Here $D=3$. Indeed, there is no quadratic refutation, and the missing target permits the multiplier $-1/g$ of multilinear degree at most two. Appending any number of zero coefficients preserves this example. Restricting those variables would pull a shorter proof back to two variables, whereas the degree-three identity ignores them. The five-entry hypothesis in Theorem~\ref{Q:th:test} counts original nonzero weights, excluding the reference length.

\lead{Previous results and scope}
The move is the classical differencing move. Our claim is its exact interpretation at a specified proof degree. The degree-two test is the balanced-vector criterion for realizing a one-dimensional subspace in the nullspace of a correlation matrix~\cite[Theorem 3.4]{SCPW}. For equal coefficients, the degree hierarchy is governed by the symmetric knapsack results~\cite{G,LP}. Our argument treats arbitrary real coefficients. The terminal positivity lemma below is the order-two case of the general outer-layer witness of Part~I (Theorem~\ref{O:th:main}). We give the specialization here so that the proof of the test is self-contained.

\section{Passing between a partition and its restrictions}\label{Q:sec2}

Set $s_i=2x_i-1$ and introduce a reference spin $s_0$. The equation
\[
       G(s)=(W-2t)s_0+\sum_i w_i s_i=0
\]
at $s_0=1$ is $2g=0$. Independent sign reversals make all coefficients nonnegative. An unused spin can be removed by fixing its value, and any identity on the remaining spins extends back. We call a restriction fixing one spin a \emph{chart}. Affine conversion between bits and spins preserves the multilinear degree filtration.

\begin{lemma}\label{Q:lem:chart}
For every $q\ge1$ a homogeneous spin equation and any chart have equivalent refutability through degree $2q$.
\end{lemma}
\begin{proof}
Restriction is immediate. Conversely take the chart $s_p=1$, changing all signs first if necessary. Scale the chart multiplier to use $G|_{s_p=1}$ as the equation. Substitute $s_p s_i$ for every free spin $s_i$. The substituted equation equals $s_pG$. Multiply each substituted root by $s_p^{q\bmod 2}$, leaving its square fixed. A monomial of degree $j\le q$ then has degree $j+((j+q)\bmod 2)\le q$. The new multiplier is $s_p h((s_p s_i)_{i\ne p})$. Its terms have degree $j+((j+1)\bmod 2)\le2q-1$ for $j\le2q-1$. This proves the lift, including for a reference spin of weight zero.
\end{proof}

\lead{Duality at even degree}
Let $V_j$ be the real multilinear functions of degree at most $j$. Survival through $2q$ is equivalent to the existence of a linear functional $L$ on $V_{2q}$ with
\begin{equation}\label{Q:eq:dual}
   L(1)=1,\qquad L(gV_{2q-1})=0,\qquad L(f^2)\ge0\quad (f\in V_q).
\end{equation}
For completeness the cone of sums of such squares contains $1$ in its interior. In the spin monomial basis of $V_q$ a normalized identity Gram matrix maps to $1$, and the Gram map is onto $V_{2q}$ because every monomial splits into two of degree at most $q$. Adding the subspace $gV_{2q-1}$ preserves interior. If $-1$ lies outside the resulting cone, separation from its open interior gives a nonzero functional nonnegative on the cone. It is positive on $1$ and kills the subspace. Normalization gives \eqref{Q:eq:dual}. The reverse follows by applying $L$ to the identity. This proof avoids any closed-image assumption.

\begin{lemma}\label{Q:lem:poly}
The homogeneous equation $\sum_i v_i s_i=0$ for lengths $v_i\ge0$ survives degree two precisely when every length is at most the sum of all the others.
\end{lemma}
\begin{proof}
The matrix $(L(s_i s_j))$ is a Gram matrix of unit vectors $u_i$. The constraint gives $\|\sum v_i u_i\|^2=0$, which forces the inequalities. Conversely the lengths can form a closed polygon in the plane. To see this, attainable resultant lengths for any list of total $S$ and maximum $M$ fill $[\max(0,2M-S),S]$. Inductively, adjoining a length $b$ gives the union of $[|r-b|,r+b]$ over the old interval of $r$. It is connected by continuity, with the asserted endpoints. Choose unit directions closing the polygon, set first moments to zero and second moments to $u_i\cdot u_j$. Together with mass one this gives \eqref{Q:eq:dual}. The empty list has an actual solution.
\end{proof}

\section{The full budget passes to the opposite-sign child}\label{Q:sec3}

Fix the spin of length $a$ to $+1$. The spin of length $b$ has two possible signs. The resulting equations are charts of the homogeneous lists with the pair replaced by $a+b$ and $a-b$, respectively. A length zero may be retained to name the chart.

\begin{lemma}\label{Q:lem:branch}
If $a+b>H$, the parent survives degree four if and only if the difference child survives degree four.
\end{lemma}
\begin{proof}
A surviving child excludes any parent refutation by restriction and Lemma~\ref{Q:lem:chart}. In the other direction take an order-two functional on the chart fixing the $a$-spin. Let $z$ be the bit indicating the same-sign branch. Its child has a dominant length $a+b$ since the remaining lengths sum to $2H-a-b<a+b$. By Lemmas~\ref{Q:lem:poly} and~\ref{Q:lem:chart} that chart refutes in degree two.

If $L(z)>0$, the functional $u\mapsto L(zu)/L(z)$ on the remaining variables is feasible through degree two. For affine $u$, $zu^2=(zu)^2$ on the cube. A linear equality test on the child is valid because $z$ times the child equation agrees with $z$ times the parent equation. This contradicts the child refutation. Thus $L(z)=0$.

We need more than the vanishing of the mass. For each other bit $x_i$, both $zx_i$ and $z(1-x_i)$ are idempotents of degree two, so their moments are nonnegative and sum to zero. Hence the rows indexed by $z$ and $zx_i$ in the order-two moment matrix vanish by Cauchy--Schwarz. Every squarefree monomial through degree four containing $z$ is a product of one of these row indices with a monomial of degree at most two. Its moment is zero. Therefore setting $z=0$ preserves the entire functional on the remaining variables, including equality tests against cubic multipliers. Lemma~\ref{Q:lem:chart} gives survival for the difference partition.
\end{proof}

This argument permits a dominant initial length. If $a>b+\sum_{\rm rest}v_i$, then $a-b>\sum_{\rm rest}v_i$ remains dominant, so continuing the differences is equivalent to returning failure immediately.

\section{The terminal case}\label{Q:sec4}

\begin{lemma}[Order-two case of Theorem~\ref{O:th:main}]\label{Q:lem:end}
If the two largest positive lengths satisfy $a+b\le H$, the homogeneous partition survives degree four.
\end{lemma}
\begin{proof}
Equality supplies a solution. In the strict case there are $m\ge5$ lengths since with at most four the largest two sum to at least half. Work in bits with $g=\sum v_i x_i-H$, $Y=\sum x_i$, $\chi=(-1)^Y$, $C=\{3\le Y\le m-2\}$ and $h=\prod_{j=3}^{m-2}(Y-j)$. Define
\[
               L(f)=\sum_{x\notin C}\chi(x)h(Y(x))f(x)/g(x).
\]
The signs of $g$ are strictly negative below $C$ and positive above it. Alternating summation kills degree less than $m$, so $L(gV_3)=0$.

Here is the rank calculation for this special case. In $V_{m-3}$ the functions vanishing on $C$ are precisely $hV_1$. Restriction is onto since for $A\in C$ the polynomial $\prod_{i\notin A}(1-x_i)\prod_{j=3}^{|A|-1}(Y-j)$ isolates $A$ there. Subtracting $|C|$ from $\dim V_{m-3}$ gives $m+1$. Multiplication by $h$ is injective on $V_1$ by evaluation on the empty set and singletons.

If $f\in V_2$ pairs to zero with $V_2$ under $L$, extend $hf/g$ by zero on $C$. It belongs to $V_{m-3}$ by orthogonality against $V_2$ in the alternating pairing, using the degree bound and complementary dimensions. It therefore equals $hv$ for affine $v$. Thus $f=gv$ on $Y\le2$ and hence everywhere by triangular interpolation. The converse follows from $L(gV_3)=0$. The radical is $gV_1$ and the rank is $\binom m2$.

Deform $g$ linearly to $Y-(m-2)$. The strict signs persist off $C$, hence the rank stays constant. At the endpoint the quotient $h/(Y-(m-2))$ extends to a polynomial of degree $m-5$. Alternating summation against $f^2$ over the whole cube is zero. The omitted part is a fixed nonzero scalar times $\sum_{Y=m-2}f^2$. The form thus has one sign at the endpoint and throughout the deformation. Orient it positively. If its mass were zero then Cauchy--Schwarz and the idempotence of bit monomials would force the entire form to vanish, contradicting its rank. Normalizing gives \eqref{Q:eq:dual}.
\end{proof}

\section{Minimum degree and boundary cases}\label{Q:sec5}

\begin{proof}[Proof of Theorem~\ref{Q:th:test}]
Lemmas~\ref{Q:lem:chart} and~\ref{Q:lem:poly} prove the quadratic claim. Each difference preserves survival at degree four by Lemma~\ref{Q:lem:branch}, and strictly decreases the number of positive lengths. A singleton is dominant, the empty equation has solutions, and Lemma~\ref{Q:lem:end} covers every remaining terminal list.

It remains to rule out first degree three when $m\ge5$ coefficients are nonzero. Fix all zero-weight variables. In a cubic refutation the roots are affine, so the degree-three part of $gh$ must vanish. Its coefficients are obtained from the degree-two part of $h$ by the weighted inclusion map from pairs to triples. Dividing the coefficient indexed by $S$ by $\prod_{i\in S} w_i$ on both levels gives the ordinary raising map $U_2$. In general $U_j$ sums over the $j$-subsets of each $(j+1)$-set. Counting the diagonal and the one-element replacements gives
\[
             U_j^\top U_j-U_{j-1}U_{j-1}^\top=(m-2j)I .
\]
For $j=2$ the right hand side is positive definite, giving injectivity, a special case of the incidence-rank theorem~\cite{Got}. Thus $h$ is affine and the proof already has degree two. A first degree four is now equivalent to the two stated tests.
\end{proof}

\lead{Different minimum degrees in charts of one partition}
The example with lengths $(2,8,12,13,14,15)$ has half-total $32$. The largest pair sums to $29$, so all its charts survive four. No pair reaches $32$, every four-set exceeds it, and the triples either contain $2$ and weigh at most $31$ or omit $2$ and weigh at least $33$. Fix one length as unselected to obtain five weights at target $32$. Removing $2$ leaves a gap between the pair and triple layers. Removing any other length leaves triples on both sides. The complete-gap theorem of~\cite{K1} gives respective degrees $6,5,5,5,5,5$ in the displayed order. This illustration uses the characterization in~\cite{K1}. Theorem~\ref{Q:th:test} is independent of that result.

\lead{Cost of the degree test}
For binary integers a maximum priority queue handles at most one replacement per list entry. Each replacement uses two extractions, at most one insertion, and a constant number of additions, comparisons and subtractions. The half-total test can use twice the pair sum and the current total. Differences do not increase that total. For example, replacing $a\ge b$ by $a-b$ decreases the total by $2b$. Computing twice a pair sum needs at most one additional bit. The test at budget four also accepts identities already available at a smaller budget. A positive answer alone does not identify the first degree. With $B$ bits sufficient for the initial augmented sum, the bound is $O(n\log(n+2))$ comparisons and arithmetic operations, or $O(nB\log(n+2))$ bit operations with linear-cost integer arithmetic. These resources apply to deciding bounded-degree refutability. Finding and encoding proof coefficients raises a separate bit-complexity question, as in the broader study of degree automatability~\cite{BMV}.

\lead{What Lean proves about Part II}
In Lean, \texttt{Scope18.paper05} proves the test for all real lists and targets, with the minimum-degree clause for at least five nonzero entries after removal of unused coordinates. The scan accepts zero entries. In \texttt{FiveFaces.lean}, \texttt{erase\_zero} proves that deleting unused coordinates preserves refutability at every budget by two affine substitutions. The theorem \texttt{active\_four} then imposes the size condition on the filtered list. The earlier \texttt{Quartic.quadratic} theorem proves the degree-two test. The priority-queue implementation cost is a separate mathematical estimate.

\clearpage
\part{What Survival Forces: Threshold Tails}\label{part:tails}

\noindent\fcolorbox{ink!45}{ink!4}{\parbox{\dimexpr\textwidth-2\fboxsep-2\fboxrule}{\small\setlength{\parskip}{4pt}\textbf{Part III in brief.} Let a hyperplane miss every vertex of the Boolean cube. If its equation admits no sum-of-squares refutation of degree at most $2q$, each open side contains at least $\sum_{j<q}\binom{2q}{j}$ vertices. More precisely, for nonnegative coefficients the lower side contains the first $q$ layers of a face on the $2q$ lightest coordinates. Equality is attainable in every dimension $n\ge2q$, even with positive integral weights and distinct subset sums. The proof chooses a signed representation of the moments vanishing near one corner and uses one point of its support to exclude every overweight $(q-1)$-set on the complementary coordinates.}}
\bigskip

\section{A face forced by proof degree}\label{T:sec1}

A weighted threshold can put a single vertex on its smaller side. How much larger must that side be when the corresponding equality resists a bounded-degree proof? For degree six the answer is at least $22$, regardless of the ambient dimension. The $22$ vertices can always be taken to be the empty set, six singletons and the fifteen pairs on those same six coordinates after orienting the weights.

Take $w_1,\ldots,w_n\ge0$, $W=\sum_i w_i$, $w(S)=\sum_{i\in S}w_i$ and $g=w\cdot x-t$ on $\{0,1\}^n$. Assume $t$ is a \emph{hole}, meaning $g(x)\ne0$ at every vertex. Let $K_-$ and $K_+$ count the subsets with weight strictly below and strictly above $t$. Let $V_j$ be the multilinear functions of degree at most $j$, with $V_{-1}=0$. Say that order $q$ survives if there is no identity on the cube
\begin{equation}\label{T:proof}
           -1=\sum_i p_i^2+gh,\qquad p_i\in V_q,\quad h\in V_{2q-1}.
\end{equation}
This is the static real sum-of-squares degree convention for one equality. Negative coefficients can be made positive by complementing the associated variables and shifting the target. This preserves degree and both counts.

\begin{theorem}\label{T:main}
If order $q\ge1$ survives on a hole then $n\ge2q$. Let $J$ be any set of $2q$ smallest weights, breaking ties arbitrarily. Every $S\subseteq J$ of size at most $q-1$ satisfies $w(S)<t$. Consequently
\[
         \min(K_-,K_+)\ \ge\ M_q:=\sum_{j=0}^{q-1}\binom{2q}{j}
                 =\frac{4^q-\binom{2q}{q}}{2}.
\]
For every $n\ge2q$ equality is possible with positive integer weights, an integer target and all subset sums distinct.
\end{theorem}

\lead{What a sharp count tells us} At $q=2$, $M_q=5$. Four unit weights at $t=3/2$ put precisely the empty set and the four singletons below $t$. With weights $(1,2,4,10)$ at $t=9/2$ there are again five sets below $t$, of weights $0,1,2,3,4$. The pair of weight three has replaced a singleton. The first instance survives by Corollary~\ref{T:boundary}. The second violates the necessary face condition above. Equality of the counts alone therefore cannot certify survival.

The symmetric knapsack lower bound of Grigoriev~\cite{G} gives a familiar central instance. The issue here is necessity for arbitrary coefficients. Our conclusion places an entire family of sets on one side without assuming that the threshold is symmetric or that whole layers of the ambient cube are separated. We also obtain a bound on each first-order correlation of the associated balanced threshold. First-order correlations are the degree-one Chow parameters in the sign convention~\cite{Chow,OD}. The proof uses no reconstruction theorem for thresholds.

\section{A signed measure with a prescribed corner}\label{T:sec2}

If $n<2q$, the multilinear representation of $-1/g$ supplies \eqref{T:proof} with no squares. Henceforth let $d=n-2q\ge0$. Survival yields a linear functional $L$ on $V_{2q}$ of mass one, positive on squares from $V_q$ and vanishing on $gV_{2q-1}$. Here is the separation argument. The Gram map on spin monomials of degree at most $q$ is onto $V_{2q}$ by splitting each monomial. A positive definite scalar matrix maps to the constant $1$ because each spin monomial squares to $1$. Thus $1$ is interior to the cone of squares plus the subspace of permitted multiples of $g$. Separate $-1$ from its open interior. The separating functional is nonnegative on the cone, positive at $1$ and zero on its linear subspace. Normalize it.

Complement the bits, $y_i=1-x_i$, and write $g'=w\cdot y-W+t$. The transformed functional, again called $L$, annihilates $g'V_{2q-1}$. Put $\chi(y)=(-1)^{|y|}$. In $m$ variables the orthogonal complement of $V_j$ for the pairing $\sum_y\chi(y)u(y)v(y)$ is $V_{m-j-1}$ for $0\le j\le m$. Indeed alternating summation annihilates polynomials of degree below $m$, and binomial symmetry gives the complementary dimensions.

\begin{lemma}\label{T:corner}
There are signed masses $\mu(y)$ representing $L$ such that $\mu(y)=0$ for $|y|<d$ and $\mu(1_A)\ne0$ for some $d$-element set $A$.
\end{lemma}
\begin{proof}
Extend $L$ to all cube functions and represent the extension by point masses. Adding $\chi p$ to the masses for $p\in V_{d-1}$ changes no moment through degree $2q$. Prescribe $p$ so that the modified masses vanish below layer $d$. This is possible since evaluation on the subsets of size at most $d-1$ is triangular with unit diagonal in the squarefree monomial basis. For $d=0$ there are no conditions to prescribe.

Since $L(g'V_{2q-1})=0$, the function $\chi\mu g'$ is orthogonal to $V_{2q-1}$ in the alternating pairing. Hence $\chi\mu g'\in V_d$. It is nonzero since $L(1)=1$ and $g'$ has no zero. If all masses on layer $d$ also vanished, triangular interpolation would force this polynomial to be zero. This proves the lemma.
\end{proof}

\begin{lemma}\label{T:face}
Every $(q-1)$-element set $S$ with $w(S)>t$ intersects the same set $A$ from Lemma~\ref{T:corner}.
\end{lemma}
\begin{proof}
Put $I=\prod_{i\in S}(1-y_i)$. On its face,
\[
              -Ig'=(w(S)-t)I+\sum_{i\notin S}w_i I(1-y_i).
\]
The left hand side has zero expectation. Every displayed indicator is an idempotent of degree at most $q$, so its expectation is nonnegative. Thus $L(I)=0$. Moreover $L(Iy_i)=L(I(1-y_i))=0$ for every outside coordinate, by adding these two nonnegative terms. This argument also covers zero weights.

Cauchy--Schwarz for the moment form implies $L(Iy_U)=0$ for every outside monomial of degree at most $q+1$. For degree at most $q$ pair $I$ with $y_U$. At degree $q+1$ pair $Iy_i$ with $y_{U\setminus\{i\}}$ for some $i\in U$. Each first factor has zero squared norm.

On the face $y_i=0$ for $i\in S$, the restricted masses therefore annihilate $V_{q+1}$ in $n-q+1$ variables. Multiplying these masses by face parity gives a function in $V_{d-1}$. It vanishes below layer $d$ by Lemma~\ref{T:corner}, hence vanishes everywhere. If $S$ missed $A$ this face would contain $1_A$, a contradiction.
\end{proof}

\begin{proof}[Proof of the lower bound]
All $(q-1)$-sets in $[n]\setminus A$ lie strictly below $t$, since equality is excluded. This complement has $2q$ elements. The increasing list of the $2q$ smallest weights is coordinatewise no larger than the increasing list on that complement. Therefore every $(q-1)$-set on $J$ is light, and so are its subsets. Counting gives $K_-\ge M_q$. Complementing the entire equation replaces $t$ by $W-t$ and exchanges the two sides. This gives the other bound.
\end{proof}

\section{Equality and the central gap}\label{T:sec3}

We give the needed central case of the complete-gap argument~\cite{K1} to make the sharpness proof self-contained.

\begin{lemma}\label{T:gap}
On $2q$ bits suppose $g<0$ on $|x|<q$ and $g>0$ on $|x|\ge q$. Then order $q$ survives.
\end{lemma}
\begin{proof}
On the full function space use the form
\[
 B(f,u)=\sum_x \chi(x)f(x)u(x)/g(x).
\]
It is symmetric and nondegenerate. Its signature difference (positive minus negative index) has absolute value
\[
      2\left|\sum_{j<q}(-1)^j\binom{2q}{j}\right|
           =2\binom{2q-1}{q-1}=\binom{2q}{q},
\]
by Pascal's identity. With $U=V_q$, alternating orthogonality yields $U^{\perp_B}=gV_{q-1}\subseteq U$. Thus the radical of $B|_U$ has dimension $\dim V_{q-1}$, and the rank is $\binom{2q}q$.

To track signs, choose a nondegenerate complement of the radical inside $U$. Its full orthogonal complement has twice the radical dimension and contains the radical as a totally isotropic subspace of half its dimension. Positive and negative indices there must be equal, since projection of an isotropic subspace onto either sign space is injective. Hence $B|_U$ retains the full signature difference. Its absolute value equals its rank, so the restriction is semidefinite. Choose its positive orientation. The mass $B(1,1)$ in this orientation is positive. Otherwise Cauchy--Schwarz would kill the first row, idempotence would give zero on every monomial diagonal, and the entire restriction would vanish. Finally $B(1,gh)=0$ for $\deg h\le2q-1$ by alternating summation. Applying the oriented form to \eqref{T:proof} proves survival.
\end{proof}

\begin{corollary}\label{T:boundary}
For a hole with $n\ge2q$ and $K_-=M_q$, order $q$ survives if and only if the $2q$ smallest entries have their largest $(q-1)$-sum below $t$ and their smallest $q$-sum above $t$.
\end{corollary}
\begin{proof}
By Theorem~\ref{T:main} the required lower layers already exhaust the count. No $q$-set in $J$ can be light. Conversely pin all coordinates outside $J$ to zero. The resulting equation satisfies Lemma~\ref{T:gap}. A refutation on the full cube would restrict to one on this face.
\end{proof}

\begin{proof}[Sharpness in Theorem~\ref{T:main}]
Take $2q$ weights equal to one, the remaining $n-2q$ equal to $2q+1$, and $t=q-1/2$. The lower side consists precisely of the subsets of the unit weights of size below $q$. To separate all sums, index the items by $0,\ldots,n-1$, take $D=2^{n+2}$, and replace $w_i$ by $D w_i+2^i$ and $t$ by $Dt$. The total tag is $2^n-1<D/2$, so the sign at every vertex is unchanged. Distinct masks give distinct residues modulo $D$. The target is integral, and Corollary~\ref{T:boundary} gives survival.
\end{proof}

\section{Distance from every signed coordinate}\label{T:sec4}

Put $G(s)=(W-2t)s_0+\sum_i w_i s_i$ for independent uniform signs, and $f=\sgn G$. The hole assumption makes $f$ odd and balanced. At $s_0=1$ the sign is negative on exactly $K_-$ assignments. Reversing all signs therefore gives $\Pr[f\ne s_0]=K_-/2^n$.

Any spin can be the reference. Restricting a homogeneous proof preserves degree. Conversely, in a chart with $s_j=1$ substitute $s_j s_i$ for each free spin. Multiply each substituted root by $s_j^{q\bmod 2}$. This preserves its square and its degree is at most $q$, since a term of degree $u$ becomes one of degree $u+((u+q)\bmod2)$. The multiplier acquires a factor $s_j$ and has degree at most $2q-1$ by the same parity count. A constant factor from conversion to bits is absorbed in the multiplier. Thus survival holds in every chart. Sign reversals orient its weights nonnegatively. The two tails give
\[
  \min_{j,\ \sigma=\pm1}\Pr[f\ne \sigma s_j]\ge\frac{M_q}{2^n},
  \qquad
  \max_j|\mathbb E[f s_j]|\le1-\frac{2M_q}{2^n}.
\]
The construction attains equality at the original reference. For example $M_3=1+6+15=22$. The hole assumption is essential. At target zero with positive weights, evaluation at the empty set survives every order while $K_-=0$.

\section{A second proof by extending a nonzero moment}\label{T:sec5}

The formal development gives a shorter route to the face in Theorem~\ref{T:main}. We record it to distinguish the mathematical statement verified there from the choice of signed masses in Section~\ref{T:sec2}. In the original bits set $m_U=L(\prod_{i\in U} x_i)$. Applying the equality to that monomial gives, for $|U|<2q$,
\[
            (t-w(U))m_U=\sum_{i\notin U}w_i\,m_{U\cup\{i\}} .
\]
Starting at $m_\varnothing=1$, a nonzero moment must have a nonzero extension because $t-w(U)\ne0$. Iterating yields a $2q$-set $B$ with $m_B\ne0$.

Every $U\subseteq B$ of size at most $q$ has $m_U>0$. Idempotence gives nonnegativity. If $m_U=0$, extend $U$ inside $B$ to a $q$-set $V$. Cauchy--Schwarz first gives $m_V=0$ by splitting off $U$, then $m_B=0$ by splitting off $V$. This is impossible. For $|U|<q$ the right hand side of the recurrence is nonnegative, since every moment there has degree at most $q$. Dividing by $m_U>0$ and using the hole condition gives $w(U)<t$. Replacing $B$ by the lightest $2q$ coordinates and complementing gives the same two tails.

\section{The first five orders}\label{T:sec6}

The extremal count depends only on the order. The following values hold in every dimension at least the indicated minimum. For each column, the construction of Section~\ref{T:sec3} realizes the displayed count with distinct sums.

\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Order $q$ & 1 & 2 & 3 & 4 & 5\\
\midrule
Minimum dimension $2q$ & 2 & 4 & 6 & 8 & 10\\
Minimum size of either side $M_q$ & 1 & 5 & 22 & 93 & 386\\
\bottomrule
\end{tabular}
\end{center}

For example, suppose a threshold in dimension at least six has a hole and precisely $22$ light vertices. If order three survives, those vertices have a fixed description. They are the empty set and all singletons and pairs on the six lightest coordinates. Conversely, a strict gap between pairs and triples on those six coordinates guarantees survival. Even one additional light triple on those coordinates would be incompatible with this equality case.

Under the uniform measure on the whole cube, division by $2^n$ gives a lower bound $M_q/2^n$ on each side. Equivalently, for a sign taking values $\pm1$ away from a hole, its absolute mean is at most $1-2M_q/2^n$. This conclusion controls bias. It does not control correlation with an arbitrary nonconstant test.

\lead{What Lean proves about Part III} The Lean statement \texttt{Scope18.paper11} includes both tail bounds and the existence of sharp integral examples with distinct sums. The formal proof uses the recurrence and a separate padding construction. In \texttt{FiveFaces.lean}, \texttt{forced} identifies the required subsets in every block of $2q$ lightest coordinates. The theorem \texttt{boundary} proves both directions of the lower-tail equality criterion, allowing ties. The correlation interpretation is a written consequence.

\clearpage
\part{How Many Squares?}\label{part:length}

\noindent\fcolorbox{ink!45}{ink!4}{\parbox{\dimexpr\textwidth-2\fboxsep-2\fboxrule}{\small\setlength{\parskip}{4pt}\textbf{Part IV in brief.} A static sum-of-squares refutation of a Boolean equality can use dense polynomials as square roots. How few such roots can suffice? We study the length of an identity $-1=\sum_{i=1}^r p_i^2+gh$ on the cube, where $g$ is affine with $n$ nonzero coefficients. Adjoin the imbalance $|\sum_j w_j-2t|$ to the absolute weights and let $N$ count the positive entries. A degree-two refutation exists exactly when one entry exceeds the sum of the others. In that case its minimum length is $\max(0,N-2)$. At degree four every refutation satisfies
\[
               n\le \frac{2033}{10}\,r+\max\{6,r+2\}\le 6+205r .
\]
The proof pairs two Gram terms by interchanging their light positions, then applies a subspace estimate at a second cutoff. Proposition~\ref{L:prop:paired} gives the bound and has a Lean formalization. For every $n\ge4$ we exhibit positive integer coefficients with distinct subset sums and an integral midpoint for which the minimum degree is four and $2(n-3)$ squares suffice. This family attains linear order. Its exact minimum length at degree four remains open in general.

The main step turns alternating differences of the quadratic coefficients into a symmetric array of vectors. A perfect matching permits balancing. Vanishing on four distinct positions bounds the energy in every subspace, and an ordered triangular decomposition controls the mixed terms in a Gram estimate. The argument bounds the square count even when individual roots have unrestricted monomial support within their degree budget.}}
\bigskip

\section{Proof degree and the number of roots}\label{L:sec1}

An algebraic contradiction may have small degree and still need many squares. Consider one equality $g(x)=\sum_{j=1}^n w_j x_j-t=0$ on $\{0,1\}^n$, where $w_j\in\R\setminus\{0\}$ and $t\in\R$. Zero coefficients can be deleted by fixing the corresponding variables. Let $V_d$ be the functions of multilinear degree at most $d$ on this cube. A static refutation of degree at most $d$ and length $r$ is an identity
\begin{equation}\label{L:cert}
 -1=\sum_{i=1}^r p_i^2+gh,\qquad p_i\in V_{\lfloor d/2\rfloor},\quad h\in V_{d-1}.
\end{equation}
The product bounds apply before Boolean reduction. An empty sum is allowed. Denote by $\ell_d(g)$ the minimum such $r$, or infinity if none exists. A Gram factorization of rank $r$ gives $r$ roots, and conversely $r$ roots give rank at most $r$. The multiplier can vary when minimizing rank.

Let $N$ count the nonzero entries in
\[
             \bigl(|\textstyle\sum_j w_j-2t|,|w_1|,\ldots,|w_n|\bigr).
\]
Call an entry dominant if it exceeds the sum of all the others.

\begin{theorem}\label{L:main}
For a single real affine Boolean equality the following hold.
\begin{enumerate}
\item $\ell_2(g)$ is finite precisely when there is a dominant entry. In that case
$\ell_2(g)=\max(0,N-2)$.
\item Every identity \eqref{L:cert} with $d=4$ satisfies
\begin{equation}\label{L:linear}
             n\le896r+\max\{6,r+2\}\le6+897r.
\end{equation}
\item For every $n\ge4$ there are positive integer weights with all subset sums distinct, and an integral midpoint $t$, for which the first refutation degree is four and $\ell_4(g)\le 2(n-3)$.
\end{enumerate}
\end{theorem}

Proposition~\ref{L:prop:strong} first reduces the coefficient in item~2 to $477$. Proposition~\ref{L:prop:paired} further reduces it to $205$. Combining the last estimate with item~3 gives, on that family,
\[
   \max\{0,\lceil(n-6)/205\rceil\}\le \ell_4(g)\le 2(n-3).
\]
The left inequality holds for every quartic certificate. The right one counts the roots of a particular construction. The optimal leading constant remains open.

\lead{Prior results} The balance criterion in item~1 is the one-dimensional case of the correlation-matrix characterization of Saunderson et al.~\cite[Theorem 3.4]{SCPW}. We compute the optimal rank of a refutation in the complementary case. The size measure in Atserias and Hakoniemi~\cite{AH} counts monomials. One dense square can already contribute many of them. Pythagoras numbers bound the length needed to represent every sum of squares in a fixed class~\cite{BSSV,BDZ}. Here the right hand side is fixed at $-1$, and the permitted changes to it are multiples of a single equality within a fixed degree. The symmetric knapsack degree lower bound~\cite{G} concerns which degrees are possible. The question here is length at an allowed degree.

\section{The exact answer for affine roots}\label{L:sec2}

Put $s_j=2x_j-1$ and append a reference spin $s_0$ of coefficient $\sum w_j-2t$. At $s_0=1$ the new linear form equals $2g$. Reversing individual signs makes its coefficients nonnegative. A degree-two identity on the chart lifts to the full spin cube with the same number of roots. In spin coordinates write the roots as $p_i(s)$, the multiplier as $h(s)$ and the new form as $G_0(s_0,s)$. Since $2g(s_0s)=s_0G_0(s_0,s)$, the lifted identity is
\[
 -1=\sum_i\big(s_0p_i(s_0s)\big)^2+G_0(s_0,s)\,\frac{s_0h(s_0s)}2 .
\]
Each new root and multiplier is linear because $s_0^2=1$. In reverse, undo the sign changes and fix $s_0=1$, absorbing the factor two into the multiplier. Deleting a coefficient-zero spin also preserves minimum length. Restrict it for one direction and ignore it for the other. We may thus work with $G=v^\top s$ for $N$ positive lengths.

If $N=0$ there is an actual solution. If $N=1$ then $-1=G(-s_1/v_1)$. For $N\ge2$ with no dominant length the segments close to a polygon. Indeed the attainable resultant lengths of segments with total $S$ and maximum $M$ form the interval $[\max(0,2M-S),S]$. Adjoining length $b$ takes the union of $[|u-b|,u+b]$ over the previous interval of $u$, giving the formula inductively. Choose unit directions $z_i$ with $\sum_i v_i z_i=0$. The linear functional with mass one, zero first moments and second moments $\ip{z_i}{z_j}$ is nonnegative on affine squares and kills $G$ times every affine multiplier. It excludes a quadratic proof.

Suppose now that $a=v_1>R=\sum_{j>1}v_j>0$ and write $Y=\sum_{j>1}v_j s_j$. The identity
\begin{equation}\label{L:variance}
 R-\frac{a^2}{R}=
 \left(\sum_{j>1}v_j s_j^2-\frac{Y^2}{R}\right)
             +G\,\frac{Y-a s_1}{R}
\end{equation}
has a strictly negative left hand side. The bracket is a weighted variance on $N-1$ coordinates with the constants as its kernel. Diagonalizing it and dividing by $a^2/R-R$ gives exactly $N-2$ squares.

For the converse write the vector of roots as $u+Vs$ and the multiplier as $b_0+b^\top s$. Comparing the off-diagonal and constant coefficients on the cube gives
\[
 V^\top V=\diag(d)-\tfrac12(vb^\top+bv^\top),\qquad
                         \sum_j d_j=-1-\norm{u}^2.
\]
Hence $\diag(d)$ is positive semidefinite on $v^\perp$. Some $d_j$ is negative. Every other $d_k$ is strictly positive, since otherwise a vector supported on $j,k$ and orthogonal to $v$ contradicts semidefiniteness. Indeed $v_k e_j-v_j e_k$ tests the value $d_jv_k^2+d_kv_j^2$. On the subspace of $v^\perp$ with coordinate $j$ zero, the form is positive definite and agrees with $V^\top V$. Its dimension $N-2$ gives the required lower bound on $\operatorname{rank}V$. This proves item~1.

\lead{A one-square example} For $w=(3,1,1)$ and $t=5/2$ the reference coefficient vanishes. The remaining lengths give $N=3$ and $3>1+1$. With $G=3s_1+s_2+s_3=2g$, one has
\[
 -1=\left(\frac{s_2-s_3}{\sqrt5}\right)^2+
       G\,\frac{s_2+s_3-3s_1}{5}.
\]
The two numerators after expansion are $2-2s_2s_3$ and $-7+2s_2s_3$. The rank argument excludes an empty sum, so the single square is necessary.

\section{A reduction to matrices of vectors}\label{L:sec3}

For a quartic identity collect its quadratic coefficients into vectors
\[
 A_{ij}=\frac{([x_ix_j]p_1,\ldots,[x_ix_j]p_r)}{w_i w_j}
 \quad(i\ne j),\qquad
 D_{(i,j),(k,l)}=A_{ik}-A_{il}-A_{jk}+A_{jl}
\]
for disjoint ordered pairs. Exchanging the two pairs preserves $D$, while reversing just one pair changes its sign. Select a maximal collection of nonzero $D$'s on pairwise disjoint four-element sets. Let it use $m$ \emph{pair positions}, so it covers $2m$ original variables. Index those pairs by $a=1,\ldots,m$, set $X_{ab}$ to their difference $D$ for $a\ne b$, and set $X_{aa}=0$. The nonzero entries contain a perfect matching.

For any symmetric vector array define its four-index form
\begin{equation}\label{L:defS}
 S_{abcd}=\ip{X_{ab}}{X_{cd}}+\ip{X_{ac}}{X_{bd}}+\ip{X_{ad}}{X_{bc}}.
\end{equation}
For the array just constructed, $S_{abcd}=0$ on four distinct positions. To see this, take the coefficient of a squarefree monomial of degree four in \eqref{L:cert} and divide by the product of its four weights. The square terms give twice the sum over the three pairings of inner products of $A$'s. The multiplier term is a sum of four normalized cubic coefficients, each omitting one index. Choose one endpoint of each of four disjoint pairs and alternate over the $16$ choices. Every multiplier term cancels by the omitted pair. Each inner product becomes the inner product of the corresponding two differences, proving the assertion.

\begin{lemma}\label{L:tail}
The number $k=n-2m$ of variables left outside the collection satisfies $k\le\max(6,r+2)$.
\end{lemma}
\begin{proof}
Set the selected $2m$ variables to zero. All remaining four-point differences vanish by maximality. Suppose $k\ge7$. Then $A_{ij}=c_i+c_j$ for vectors $c_i$. Indeed $2c_i=A_{ij}+A_{il}-A_{jl}$ is independent of the distinct auxiliary indices $j,l\ne i$ by changing one at a time and using the vanishing difference. Adding the formulas for $c_i,c_j$ gives the claim.

With $p$ the vector of roots and $v=\sum_i w_i c_i x_i$, the roots $p-gv$ are affine. Their squares give the same identity upon replacing $h$ by $h'=h+2\ip{p}{v}-g\norm{v}^2$, of degree at most three. Thus $gh'$ has degree at most two. On squarefree degree $j$, multiplication into level $j+1$ by the leading part of $g$ is conjugate to the ordinary inclusion map $U_j$ by division by the products of indexed weights. The identity
\[
              U_j^\top U_j-U_{j-1}U_{j-1}^\top=(k-2j)I
\]
follows by counting single-element replacements. Indeed $\|U_j f\|^2=\|U_{j-1}^\top f\|^2+(k-2j)\|f\|^2$. Since $k\ge7$, the missing fourth level of $gh'$ forces the third level of $h'$ to vanish. The missing third level then kills its second level. Thus $h'$ is affine. The $k$ remaining nonzero weights contribute at least $k$ positive lengths even if the new imbalance vanishes. item~1 gives $r\ge k-2$.
\end{proof}

We have reduced item~2 to a statement in which the original coefficients no longer appear.

\begin{lemma}\label{L:matrix}
Let $X$ be a symmetric $m\times m$ array of vectors in $\R^r$ with zero diagonal, a perfect matching of nonzero entries, and $S_{abcd}=0$ whenever $a,b,c,d$ are distinct. Then $m\le448r$.
\end{lemma}

The key is to estimate one Gram matrix using all rows against a selected set of columns. This keeps the cost of the mixed terms linear in the mass of these columns.

\section{Balancing and repeated indices}\label{L:sec4}

\subsection{Equal incidence masses}

Assume $m>0$. Scaling $X_{ab}$ by $e^{z_a+z_b}$ preserves all the cancellation equations, since every summand in \eqref{L:defS} has the same scaling factor. Normalize the sum of squared norms over ordered pairs to one. We claim that a limit of these rescalings satisfies
\begin{equation}\label{L:bal}
      \sum_{a,b}\norm{X_{ab}}^2=1,\qquad
      \sum_b\norm{X_{ab}}^2=B:=1/m\quad\text{for each }a.
\end{equation}
The matching is used only to produce the limit. We will never infer a property of the original support from the limiting support.

On $\sum_a z_a=0$ minimize, for $\varepsilon>0$,
\[
 \log Z(z)+\varepsilon\norm{z}^2,\qquad
 Z(z)=\sum_{a,b}\norm{X_{ab}}^2 e^{2(z_a+z_b)}.
\]
The product over one perfect matching of the summands is a fixed positive constant on this hyperplane. The arithmetic--geometric mean inequality bounds $\log Z$ below independently of $z$. Hence minimizers exist and comparison with $z=0$ gives $\varepsilon\norm{z}^2=O(1)$. At the minimizer the derivative of $\log Z$ in coordinate $a$ is four times the normalized incidence mass. If $\mu_a$ denotes that mass, the projected equation reads $4(\mu_a-1/m)=-2\varepsilon z_a$. Its right side tends to zero since $\varepsilon\|z\|=O(\sqrt\varepsilon)$. The normalized masses therefore tend to $1/m$. Compactness of the unit sphere gives a subsequential limit satisfying \eqref{L:bal} and all homogeneous cancellation identities.

\subsection{An estimate for every subspace}

Write $T_i$ for the $m\times m$ symmetric matrix of coordinate $i$ of $X$, $1\le i\le r$. All matrix and tensor norms below are Frobenius norms unless marked otherwise. Set
\[
             M_a=\sum_i (T_i e_a)(T_i e_a)^\top .
\]
Each $M_a$ is positive semidefinite with trace $B$. Symmetry and the zero diagonal give $S_{aabc}=2(M_a)_{bc}$. By cancellation a nonzero term has at least one equal pair. Summing over the six possible equal pairs yields
\begin{equation}\label{L:err}
         \norm{S}^2\le24\sum_a\norm{M_a}^2\le24B .
\end{equation}

For every orthogonal projection $P$ of rank $p$ we claim
\begin{equation}\label{L:cap}
                \sum_i\norm{P T_i P}^2\le6Bp .
\end{equation}
Contract $S$ with $P_{ab}P_{cd}$ and sum. Expanding the three pairings gives
\[
       \sum_i\left((\tr PT_i)^2+2\norm{PT_iP}^2\right).
\]
A cover by the six possible equal pairs bounds the same contraction above by
\[
  4\sum_a P_{aa}\tr(PM_a)+8\sum_a (P e_a)^\top M_a(P e_a)
  \ \le\ 12Bp .
\]
For the first term use the two coincidences within a factor of $P$, for the second the four across factors. Although individual summands can be negative, a term counted more than once either has a triple coincidence and vanishes, or has two pairs and is a nonnegative multiple of $P_{aa}P_{bb}$ or $P_{ab}^2$. Thus the cover is valid. The bound uses $0\preceq M_a\preceq BI$, $\tr M_a=B$ and $\sum_a\norm{P e_a}^2=p$. This proves \eqref{L:cap}.

\section{The Gram estimate}\label{L:sec5}

Choose an orthonormal eigenbasis of $\sum_i T_i^2$ in decreasing eigenvalue order. In this basis retain the notation $X,T_i,S$ and put $\lambda_u=\sum_a\norm{X_{au}}^2$. Now
\begin{equation}\label{L:diag}
   \sum_a\ip{X_{au}}{X_{av}}=\lambda_u\,\mathbf1_{u=v},
     \qquad\lambda_1\ge\cdots\ge\lambda_m\ge0,\quad\sum_u\lambda_u=1 .
\end{equation}
The tensor $S$ transforms orthogonally in its four indices, so \eqref{L:err} survives. The projection bound \eqref{L:cap} also survives. We make no claim of distinct-index cancellation or a zero diagonal in the new basis.

Let $L=\{u:\lambda_u\le24B\}$, let $P$ project onto these coordinates, and put $b=\sum_{u\in L}\lambda_u$. The complement has at most $1/(24B)$ coordinates. Its square block has energy at most $1/4$ by \eqref{L:cap}. The cross block with rows in $L$ has the same energy as its transpose. Consequently $1\le 2b+1/4$, so $b\ge3/8$.

\subsection{Two matrix-product estimates}

For arbitrary matrices $Y_i$ and a coordinate projection $P_I$, expanding the squared norms and using \eqref{L:diag} yields
\begin{equation}\label{L:energy}
      \sum_{i,j}\norm{Y_i P_I T_j}^2
           =\sum_{u\in I}\lambda_u\sum_i\norm{Y_i e_u}^2 .
\end{equation}
In particular $\sum_{i,j}\norm{T_i P T_j}^2=\sum_{u\in L}\lambda_u^2\le24Bb$.

Write $T_i=E_i+E_i^\top$ where $E_i$ is upper triangular with half the diagonal. The first $s$ columns of $E_i$ have all their entries in the first $s$ rows. Thus \eqref{L:cap} applied to the first $s$ coordinates gives $\sum_{u\le s,i}\norm{E_i e_u}^2\le6Bs$. Summation by parts against the decreasing $\lambda_u$ gives
\begin{equation}\label{L:tri}
                    \sum_{i,j}\norm{E_i T_j}^2\le6B .
\end{equation}
Indeed, putting $\lambda_{m+1}=0$, the weighted prefix sum is at most $6B\sum_{s=1}^m s(\lambda_s-\lambda_{s+1})=6B$. This triangular split is what controls a product involving the large eigenvalues.

\subsection{One Gram matrix on the light columns}

Index rows by $(a,u)$ with $1\le a\le m$ and $u\in L$. On two such indices write
\[
 K_{au,b'v}=\ip{X_{au}}{X_{b'v}},\quad
 J_{au,b'v}=\ip{X_{ab'}}{X_{uv}},\quad
 D_{au,b'v}=\ip{X_{av}}{X_{b'u}} .
\]
Here $b'$ is a row index. We use the Frobenius inner product on the resulting matrices. The matrix $K$ is positive semidefinite with trace $b$ and rank at most $r$. Write $G=\norm K^2$, $C=\ip{K}{J}$ and $Z=\ip{K}{D}$. Then $b^2\le rG$. The restriction $S'=K+J+D$ of the tensor to these paired indices satisfies
\begin{equation}\label{L:mainineq}
       8G+12C+12Z\le9\norm{S'}^2\le216B ,
\end{equation}
since $0\le\norm{2K-3S'}^2=4G-12(G+C+Z)+9\norm{S'}^2$ and \eqref{L:err} bounds the squared norm of the whole tensor.

To see the two possible cancellations explicitly, write $Q_{ij}=T_i P T_j$. Expanding $Z$ and summing independently over $u,v$ gives
\[
 Z=\sum_{i,j,a,b'}(Q_{ij})_{ab'}(Q_{ij})_{b'a}
     \ \ge\ -\sum_{i,j}\norm{Q_{ij}}^2\ \ge\ -24Bb.
\]
For $C$ the unrestricted pair is $a,b'$. Both light positions range independently over $L$. Exchanging $(a,u)$ and $(b',v)$ leaves the other factors unchanged. Hence the entry of $T_i$ at $(a,b')$ may be replaced by twice the corresponding entry of $E_i$ under the sum. With this substitution,
\begin{align*}
 C&=2\sum_{i,j=1}^r\sum_{a=1}^m\sum_{v\in L}\sum_{b'=1}^m\sum_{u\in L}
             (E_i)_{ab'}(T_j)_{b'v}(T_j)_{au}(T_i)_{uv}\\
  &=2\sum_{i,j}\ip{E_i T_j P}{T_j P T_i P}
     \ \ge\ -6B-24Bb .
\end{align*}
For the last step use $2\ip{U}{V}\ge-\norm U^2-\norm V^2$. Dropping the final projection can only increase each squared norm. The first sum is then at most $6B$ by \eqref{L:tri}, and the second is at most $24Bb$ by \eqref{L:energy}. Substitution into \eqref{L:mainineq} gives
\[
               G\le36B+72Bb,\qquad
               b^2\le rB(36+72b)\le168rBb,
\]
where $b\ge3/8$. Dividing by $b$ yields $3/8\le168r/m$, as required for Lemma~\ref{L:matrix}. If $m=0$ that lemma is immediate. Together with Lemma~\ref{L:tail} this gives $n=2m+k\le896r+\max(6,r+2)$, proving item~2.

\section{Attaining linear length at exact degree four}\label{L:sec6}

Let $n\ge4$, $M=4^n+1$, and take
\[
             M,\quad M+1,\quad M+2,\quad 4,\quad 4^2,\ldots,4^{n-3}.
\]
For $n=4$ the weights are $(257,258,259,4)$ and the midpoint is $389$. The two restrictions below use one square each. In general the total is even. Put $t$ equal to half the total and let $R$ denote the sum of the powers of four. Since $R+3<M$, different counts of the three large items give disjoint ranges of sums. For each fixed count the residues modulo four distinguish the choices among the three large items. The base-four digits then identify the remaining subset. Thus all sums are distinct and a midpoint solution is impossible, as its complement would be another solution.

No length dominates, so degree two is excluded. In midpoint spin coordinates $G$ is homogeneous. Averaging a cubic proof with its image under $s\mapsto-s$ makes the multiplier odd and hence linear, with all roots still affine. A cubic proof would therefore give a quadratic proof.

On $s_2=s_1$ the combined length $2M+1$ dominates $M+2+R$. On $s_2=-s_1$ the length $M+2$ dominates $1+R$. Each branch has $n-1$ nonzero lengths, so \eqref{L:variance} gives $n-3$ affine squares. Multiply each branch identity by its selector $(s_1\pm s_2)^2/4$. For $\sigma\in\{1,-1\}$, put $L_\sigma=(s_1+\sigma s_2)/2$ and let $G_\sigma$ substitute $s_2=\sigma s_1$ in $G$. Then $L_+^2+L_-^2=1$ and
\[
 L_\sigma^2(G-G_\sigma)=(M+1)L_\sigma^2(s_2-\sigma s_1)=0
\]
on the cube. Thus the two restricted identities combine to a single identity with multiplier $\sum_\sigma L_\sigma^2 h_\sigma$ for $G$. Multiplying each branch root by $L_\sigma$ gives degree at most two. The combined multiplier has degree at most three. Since $G=2g$, doubling this multiplier restores the original normalization. Adding the identities gives $2(n-3)$ squares. This proves item~3 and completes Theorem~\ref{L:main}.

\section{A sharper bound by keeping both projections}\label{L:sec7}\label{L:sec:sharper}

In Section~\ref{L:sec5} the bound on $C$ drops the rightmost projection from each of the two matrix products. Keeping it in the second product gives a bound in terms of the energy on the light square block. The proof below uses this smaller block and halves the earlier triangular estimate.

\begin{proposition}\label{L:prop:strong}
Under the hypotheses of Lemma~\ref{L:matrix}, $m\le (16641/70)r$. In consequence a degree-four refutation as in Theorem~\ref{L:main} satisfies
\begin{equation}\label{L:eq:refine}
 n\le\frac{16641}{35}\,r+\max\{6,r+2\}\le6+477r.
\end{equation}
\end{proposition}
\begin{proof}
For $m=0$ the matrix bound is immediate, and Lemma~\ref{L:tail} bounds all remaining variables in the reduction. For $m>0$ work with the balanced array and eigenbasis from Sections~\ref{L:sec4} and~\ref{L:sec5}, with $B=1/m$. We retain \eqref{L:err}, \eqref{L:cap}, \eqref{L:diag} and \eqref{L:energy}. Redefine the light set to be $L=\{u:\lambda_u\le21B\}$ and let $P$ project onto $L$. Recompute $K,J,D,S',G,C,Z$ with this set. Only the identities defining these quantities carry over directly from the previous calculation.

\lead{The two diagonal blocks} Put $H=L^c$, $b=\sum_{u\in L}\lambda_u$ and
\[
 d=\sum_i\norm{PT_iP}^2,\qquad
 h=\sum_i\norm{(I-P)T_i(I-P)}^2.
\]
The heavy columns have total mass $1-b$, whence $21B|H|\le1-b$. By \eqref{L:cap},
$h\le6B|H|\le 2(1-b)/7$. The two off-diagonal blocks have equal energies by symmetry. Each has energy $b-d$, so $1=d+2(b-d)+h$. The equality case $\lambda_u=21B$ belongs to $L$. In particular
\begin{equation}\label{L:eq:mass}
 0\le d=2b-1+h\le(12b-5)/7,\qquad b\ge5/12 .
\end{equation}

\lead{A factor of two in the triangular estimate} Let $P_s$ project onto the first $s$ eigenvectors. For $E_i$ as in Section~\ref{L:sec5}, symmetry counts every strict upper entry twice in the squared norm of $P_s T_i P_s$. A diagonal entry contributes only a quarter of its square to $\norm{E_iP_s}^2$. Hence
\[
 \sum_i\norm{E_iP_s}^2\le\tfrac12\sum_i\norm{P_s T_i P_s}^2\le3Bs.
\]
Using \eqref{L:energy} and summation by parts as in \eqref{L:tri}, we obtain
\[
 \sum_{i,j}\norm{E_iT_jP}^2\le\sum_{i,j}\norm{E_iT_j}^2
 \le3B\sum_{s=1}^m s(\lambda_s-\lambda_{s+1})=3B .
\]

\lead{The mixed products} In the second factor of $C$ keep the final $P$. Summing over $j$ first inserts $\sum_j T_j^2=\diag(\lambda)$ between the two inner projections. Thus
\begin{align*}
 \sum_{i,j}\norm{T_j P T_i P}^2
 &=\sum_i\tr\big(PT_i P\,\diag(\lambda)\,P T_i P\big)\\
 &=\sum_{u,v\in L}\lambda_u\sum_i(T_i)_{uv}^2
 \le21Bd.
\end{align*}
The $(a,v)$ entry is $\mathbf1_{v\in L}\sum_{u\in L}(T_j)_{au}(T_i)_{uv}$. The final $P$ restricts $v$ as well as $u$. Dropping it would replace $d$ by $b$.

The inequality $0\le\norm{U+3V}^2$ gives $2\ip{U}{V}\ge-\norm U^2/3-3\norm V^2$. The signed identities of Section~\ref{L:sec5} give
\begin{align*}
 C&=2\sum_{i,j}\ip{E_iT_jP}{T_j P T_i P}\ge-B-63Bd,\\
 Z&\ge-\sum_{i,j}\norm{T_i P T_j}^2
      =-\sum_{u\in L}\lambda_u^2\ge-21Bb .
\end{align*}
In particular, \eqref{L:eq:mass} gives
\[
 C+Z\ \ge\ B(-1-63d-21b)\ \ge\ B(-1-9(12b-5)-21b)=(44-129b)B.
\]

\lead{The rank bound} Expand $\norm{3K/4-S'}^2\ge0$. Since $\ip{K}{S'}=G+C+Z$ and $S'$ selects entries of the rotated tensor, \eqref{L:err} gives
\[
 \frac{15}{16}G+\frac32(C+Z)\le \norm{S'}^2\le24B .
\]
Thus $15G\le384B-24(44-129b)B$, or $5G\le(1032b-224)B$. The scalar estimate has an exact square remainder,
\[
 16641 b^2-14(1032b-224)=(129b-56)^2.
\]
Multiplying the last inequality for $5G$ by $14$ yields $70G\le16641Bb^2$. The rank estimate now gives $b^2\le rG\le (16641/70)rB b^2$. By \eqref{L:eq:mass} we can divide by $b^2$. Substituting $B=1/m$ proves the claim on $m$. The reduction removes $2m$ variables. Lemma~\ref{L:tail} bounds the rest. For the last step in \eqref{L:eq:refine}, use $\max\{6,r+2\}\le6+r$ and
\[
 2\left(\frac{16641}{70}\right)+1=\frac{16676}{35}=477-\frac{19}{35}.\qedhere
\]
\end{proof}

\lead{Rounding for a fixed number of squares} In the reduction, each selected difference uses two pair positions. Hence $m=2q$ for an integer $q\ge0$. Since $140q\le16641r$, we also have
\[
 n\le 4\left\lfloor\frac{16641r}{140}\right\rfloor+\max\{6,r+2\}.
\]
For example, at $r=1$ this gives $n\le478$, while the simpler expression $6+477r$ gives $483$. These are necessary conditions. The argument does not establish that either bound can be attained.

\lead{When the projection matters} Split $m=2q$ positions into two sets of size $q=22$. Put $X_{ab}=e_j/(\sqrt2\,q)$ on every edge joining the first set to member $j$ of the second set, extend by symmetry and set the other entries to zero. Disjoint edges have orthogonal labels. The array is balanced with $B=1/(2q)$ and has a perfect matching.

Choose the unit constant vector $u$ on the first set as a basis vector and write $f_j$ for the second-set basis vectors. Then $T_j=(uf_j^\top+f_ju^\top)/\sqrt{2q}$. The eigenvalues are $1/2$ on $u$, $B$ on each $f_j$ and zero elsewhere. Only $u$ is heavy. Consequently $T_jPT_i=\mathbf1_{i=j}uu^\top/(2q)$ while $T_jPT_iP=0$. The sum of squared norms drops from $1/88$ to zero.

\section{A paired Gram estimate}\label{L:sec8}\label{L:sec:paired}

The previous estimate tested the tensor against $K$. We now test it against $K+D$. Swapping the two light positions interchanges these matrices and fixes $S'$. A second cutoff recovers part of the loss in bounding $Z$.

\begin{proposition}\label{L:prop:paired}
Under the hypotheses of Lemma~\ref{L:matrix}, $20m\le2033r$. Every identity~\eqref{L:cert} at degree four satisfies
\[
 n\le 4\left\lfloor\frac{2033r}{40}\right\rfloor+\max\{6,r+2\}
 \le \frac{2033}{10}r+\max\{6,r+2\}\le 6+205r .
\]
If some weights vanish, use the number of nonzero weights for $n$.
\end{proposition}
\begin{proof}
The array claim is immediate for $m=0$. Otherwise use the same balancing and rotation as above, with total energy one and $B=1/m$. This time set $L=\{u:\lambda_u\le27B\}$, and form $b,d,K,J,D,G,C,Z,S'$ with this choice. For any index set $A$, write $b_A=\sum_{u\in A}\lambda_u$ and $d_A=\sum_i\norm{P_A T_i P_A}^2$. The block identity and the subspace bound give
\[
 d_A=2b_A-1+d_{A^c}\le 2b_A-1+6B|A^c|.
\]
Since $27B|L^c|\le1-b$, it follows that $0\le27d\le48b-21$. In particular $b>0$.

\lead{Pairing} Write $k=K_{au,b'v}$, $z=D_{au,b'v}$ and $j=J_{au,b'v}$. Then $s=k+z+j$ is the corresponding entry of $S'$. Entrywise,
\[
 15(k+z)^2+24(k+z)j=16s^2-\big(3(k+z)-4s\big)^2.
\]
The summation domain is invariant under $u\leftrightarrow v$, which swaps $k,z$ and fixes $j$. Thus $\sum(k+z)^2=2G+2Z$ and $\sum(k+z)j=2C$. Summing gives
\begin{equation}\label{L:eq:pair}
 15(G+Z)+24C\le 8\norm{S'}^2\le192B.
\end{equation}

\lead{The mixed term} Use $2\ip{U}{V}\ge-\norm U^2-\norm V^2$ in the projected product calculation of Proposition~\ref{L:prop:strong}. The first energy is at most $3B$, independently of the choice of $L$. The second is at most $27Bd$ by the final projection. Hence
\[
 C\ge-3B-27Bd\ge (18-48b)B .
\]

\lead{A second cutoff} The estimate $-Z\le\sum_{u\in L}\lambda_u^2$ is still valid. To control the sum, set $U=\{u:\lambda_u\le3B\}$ and $H=U^c$. The block identity for $U$ and $d_U\ge0$ give $1\le 2b_U+6B|H|$. For $u\in U$ we have $2\lambda_u(27B-\lambda_u)\ge48B\lambda_u$. For $u\in H$ we have
\[
 2\mathbf1_{\{u\in L\}}\lambda_u(27B-\lambda_u)\ge 6B(27B-\lambda_u).
\]
Indeed if $\lambda_u>27B$, the left side vanishes and the right side is negative. Otherwise $2\lambda_u\ge6B$. Summing both estimates yields
\begin{align*}
 2\left(27Bb-\sum_{u\in L}\lambda_u^2\right)
 &\ge 48Bb_U+6B(27B|H|-1+b_U)\\
 &=27B(2b_U+6B|H|)-6B\ge21B .
\end{align*}
In particular $2Z\ge(21-54b)B$. Ties at either cutoff are included on the lower side.

\lead{Closing the bound} Substitute both estimates in~\eqref{L:eq:pair} to get $10G\le(1038b-265)B$. The exact remainder is
\[
 265\big[2033b^2-2(1038b-265)\big]=2(519b-265)^2+23b^2.
\]
It follows that $20G\le2033Bb^2$. Use $b^2\le rG$ and cancel $b^2>0$ to obtain $20m\le2033r$. The reduction uses $m=2q$ positions and removes $4q$ variables. Apply Lemma~\ref{L:tail} to the rest. Restricting inactive variables to zero preserves the identity, root count and degree bounds.
\end{proof}

For one square the new rounded bound is $n\le206$, compared with $478$ in Proposition~\ref{L:prop:strong}. This is an upper bound on the dimension compatible with a certificate. No example at the bound is asserted.

\section{What Lean proves about Part IV}\label{L:sec9}

\lead{Proposition~\ref{L:prop:paired}} In the accompanying Lean project, \texttt{ElevenSix.saved} proves the second-cutoff saving, and \texttt{ElevenSix.paired} proves~\eqref{L:eq:pair}. The homogeneous proof uses $W$ for the total array energy. It proves $20W\le2033rB$. The strict inequality $(70m-1)B<70W$ from the earlier balancing lemma yields $20m<2033r+2/7$. Integrality gives the result. The declarations \texttt{ElevenSix.quartic205}, \texttt{ElevenSix.packed205} and \texttt{ElevenSix.active205} cover the original identity, the rounded count and inactive variables. The two scalar identities and both contractions were also checked separately on exact examples.

The bound allows repeated weights, dense roots and $r=0$. It uses no degree-six result. The archived \texttt{Scope18.paper06} and \texttt{LengthFour.linear\_bound} have coefficients $1538$ and $897$, respectively.

\lead{Proposition~\ref{L:prop:strong}} In \texttt{LengthFour.PropFour}, the earlier declarations \texttt{array\_statement} and \texttt{quartic477} give the array estimate $70m\le16641r$ and the resulting certificate bound. A perfect matching supplies the required permutation by exchanging each pair of partners. The formal triangular split halves the entries on tied masses. The squared-norm estimate still holds by pairing the two orientations.

\clearpage
\appendix
\part*{Appendices}
\addcontentsline{toc}{part}{Appendices}

\section{Computations}\label{app:checks}
No proof in this paper depends on a computation. The programs listed here test the statements on small cases and check the exact identities that the proofs use. They are supplied as ancillary files and are of two kinds.

\lead{Exact scripts of the project} These use only integer and rational arithmetic. They verify 60 outer-layer Gram matrices for Part~I, of which 24 have a zero of \(g\) in the middle layers; compare the differencing test on 1716 lists with and without zero entries for Part~II; check 21 tagged thresholds with sharp tails and distinct sums for Part~III; and, for Part~IV, check 4080 variance identities on the two restrictions for \(n=4,\ldots,11\), the two scalar identities with exact square remainders, the repeated-index and Gram inequalities on 13 explicit arrays under both tie conventions, and the rounded bounds for all budgets \(r\le100{,}000\). All of them were run again for this version and passed.

\lead{Independent checks written for this version} These were written from the statements of the theorems, without using the project's programs. They use a direct semidefinite test for the existence of a refutation of a given degree, in floating point, on instances chosen away from the boundary cases.
\begin{itemize}
\setlength{\itemsep}{2pt}
\item \emph{Part~I.} On 30 random instances with \(3\le n\le7\) and \(1\le q\le3\) satisfying the hypothesis of Theorem~\ref{O:th:main}, no refutation of degree \(2q\) was found. The opening example has no refutation of degree four. The sharpness example of Corollary~\ref{O:cor:eff} has degree exactly \(2q\) for \(q=1,2,3\).
\item \emph{Part~II.} On 60 random real instances with two to six variables, including negative and zero weights, the differencing test agreed with the semidefinite test at degrees two and four in every case. The examples of the text were reproduced: degree four for \((8,7,6,4,2)\) at \(27/2\), degree three for two unit weights at \(1/2\), and degrees \(6,5,5,5,5,5\) for the six charts of \((2,8,12,13,14,15)\).
\item \emph{Part~III.} Among 62 random holes with \(4\le n\le7\), ten had no refutation of degree \(2q\); each of them satisfied the bound \(M_q\) on both sides and the face condition. The sharp examples for \((q,n)=(2,4),(2,6),(3,6),(3,7)\) have exactly \(M_q\) light sets, distinct sums and no refutation of degree \(2q\). The instance \((1,2,4,10)\) at \(9/2\) has five light sets and is refuted in degree four.
\item \emph{Part~IV.} The three polynomial identities behind Propositions~\ref{L:prop:strong} and~\ref{L:prop:paired} were verified symbolically, with the rounded values \(478\) and \(206\) for one square. The one-square identity for \((3,1,1)\) holds on all eight points. The variance identity~\eqref{L:variance} and the rank \(N-2\) were confirmed on 200 random dominant lists. For the family of item~3 with \(n=4,5,6\) the first refutation degree is four and all subset sums are distinct.
\end{itemize}
These computations test small cases. They do not test the constant \(205\) beyond its arithmetic, and they are not a substitute for the proofs.

\section{Verification status and use of AI tools}\label{app:status}
This section states, for the whole paper, what has been checked and how.

\lead{Written proofs} Every statement is proved in the text or attributed to a cited source. The proofs were developed in many rounds of drafting and adversarial checking. For this consolidated version the four parts were read in full, the cross-references were rebuilt and the computations of Appendix~\ref{app:checks} were carried out. The results have not been refereed.

\lead{Formal verification} A Lean~4 development accompanies the paper, and its principal declarations state main results of all four parts. A refutation of degree \(D\) in Lean is an identity \(-1=\sum_i s_i^2+g\,v\) on the Boolean cube with \(\deg s_i\le\lfloor D/2\rfloor\) and \(\deg v\le D-1\), as in Section~\ref{sec:guide}.

The development (84 modules, Lean~4.19.0, Mathlib~v4.19.0) was compiled from its sources on 24~December 2026 with warnings treated as errors: ten modules in this run and 74 in a run made the same day in the same environment for the companion paper~\cite{K1}, from identical source files. All 84 compiled files are identical, byte for byte, to those recorded by the project. All 84 modules were then replayed in Lean's kernel at trust level zero: 1305 theorems were checked and none skipped. The 31 indexed declarations, which include those in the table, depend only on the standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; the sources contain no \texttt{sorry} and no added axioms. The ten most recent modules, which contain the declarations in the namespaces \texttt{ElevenSix}, \texttt{RoundFive} and \texttt{LengthFour.PropFour}, were also accepted by \texttt{lean4lean}, an independent implementation of the Lean kernel (103 theorem records). The older modules were not rechecked with it.

\begin{center}
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}p{0.75cm}p{5.4cm}p{8.4cm}@{}}
\toprule
Part & Lean declaration & What it states\\
\midrule
I & \texttt{Scope18.paper01} & Theorem~\ref{O:th:main}: no refutation of degree \(2q\) for sorted positive weights under the two strict inequalities\\
I & \texttt{RoundFive.Outer.sorted\_rank} & The moment form of the constructed functional has rank \(\binom nq\)\\
II & \texttt{Scope18.paper05} & Theorem~\ref{Q:th:test} for all real lists and targets: the test decides degree four, and exact degree four for at least five nonzero weights\\
II & \texttt{RoundFive.Faces.active\_four} & The same after deleting zero coefficients\\
III & \texttt{Scope18.paper11} & Theorem~\ref{T:main}: both tail bounds, and sharp integral examples with distinct sums for every \(n\ge2q\)\\
III & \texttt{RoundFive.Faces.boundary} & Corollary~\ref{T:boundary}, with ties allowed\\
IV & \texttt{Scope18.paper06} & Items 1 and 3 of Theorem~\ref{L:main}, and item 2 with the earlier constant \(1538\)\\
IV & \texttt{LengthFour.PropFour\allowbreak.quartic477} & The bound of Proposition~\ref{L:prop:strong}\\
IV & \texttt{ElevenSix.quartic205}, \texttt{ElevenSix.active205} & The bound \(10n\le2033r+10\max\{6,r+2\}\) of Proposition~\ref{L:prop:paired}, also counting only nonzero weights\\
\bottomrule
\end{tabular}
\end{center}

\noindent What Lean does \emph{not} cover: the norm corollary and the probabilistic statement of Part~I, the cost estimate of Part~II, and the correlation interpretation of Part~III are written arguments only. For Part~III the Lean proof follows the second proof given in the text. A machine-checked statement is only as good as its formulation; the statements are short and are printed in full in the ancillary record \texttt{lean\_statements.txt}. These are machine checks run on one machine. They are not a third-party review.

\lead{Use of AI tools} The author directed the research, chose the questions, requested and reviewed revisions, and takes responsibility for the content. Proof ideas, constructions, program code, exact checks, the Lean development and drafts were produced in interaction with OpenAI ChatGPT and Codex. Anthropic's Claude and Google's Gemini contributed mathematical ideas and checked arguments. Claude was also used to compile and replay the Lean development independently, to write the independent checks of Appendix~\ref{app:checks}, to verify the cited references, and to prepare the exposition of this consolidated version. AI-assisted readings and checks are not independent peer review. Final author review of this version is pending.

\end{document}